\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[margin=26mm,top=26mm,bottom=25mm,headheight=14pt,headsep=13pt,footskip=24pt]{geometry}
\usepackage{hyperref}
\definecolor{ink}{HTML}{152F42}
\definecolor{deep}{HTML}{065B66}
\definecolor{teal}{HTML}{087E83}
\definecolor{rust}{HTML}{AB4B26}
\definecolor{muted}{HTML}{405766}
\definecolor{grid}{HTML}{B5C8CE}
\definecolor{wash}{HTML}{EAF4F3}
\definecolor{sand}{HTML}{FCEFE5}
\definecolor{stone}{HTML}{EDF1F3}
\hypersetup{colorlinks,linkcolor=deep,citecolor=deep,urlcolor=deep,
  pdftitle={Two-sided bounds for site percolation on the square lattice},
  pdfauthor={Su XU},pdfsubject={A local comparison proof with a Lean 4 certificate},
  pdfkeywords={site percolation, critical probability, square lattice, Lean 4}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\makeatletter
\def\ps@paper{%
 \def\@oddhead{\small\sffamily\color{muted}Square-lattice site percolation\hfil
   \color{deep}\rightmark}%
 \def\@oddfoot{\small\sffamily\color{muted}Su XU\quad{\color{teal}\rule[.45ex]{9mm}{.55pt}}\quad December 2026\hfil
   \color{ink}\textbf{\thepage}}%
 \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\def\ps@first{\ps@paper\def\@oddhead{}\def\@evenhead{}}
\renewcommand\section{\@startsection{section}{1}{0pt}{-9pt}{7pt}
  {\fontsize{16}{19}\selectfont\sffamily\bfseries\color{ink}}}
\makeatother
\renewcommand{\arraystretch}{1.11}
\selectfont
\newcommand{\pg}[1]{\clearpage\markright{#1}}
\newcommand{\head}[1]{\par\smallskip{\sffamily\bfseries\color{deep}#1}\par\nobreak}
\newcommand{\lead}[1]{\textcolor{deep}{\sffamily\bfseries #1}\enspace}
\newcommand{\note}[1]{\par{\small\color{muted}#1\par}}
\newcommand{\code}[1]{\textcolor{deep}{\texttt{#1}}}

\newcommand{\boxtext}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{8pt}%
  \colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{#1}}\par\endgroup\smallskip}
\newcommand{\pc}{p_{\mathrm c}}
\newcommand{\ps}{p_{\mathrm c}^{*}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\bin}[2]{\binom{#1}{#2}}
\newcommand{\mean}[1]{\overline H_{#1}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\sha}[1]{{\small\ttfamily #1}}
\newcommand{\release}{\href{https://github.com/Huya-Heimi/square-lattice-percolation-bounds/releases/tag/v4}{GitHub release v4}}
\newcommand{\pin}{\href{https://github.com/dsnsgithub/percolation-lean/tree/1900c37f3b6624e97d83e071880b4c7b7b9f3800}{\texttt{percolation-lean} at \texttt{1900c37f3b66}}}

\newcommand{\smallcap}[1]{{\sffamily\bfseries\footnotesize\color{deep}#1}}
\begin{document}
\thispagestyle{first}
\pdfbookmark[1]{The result}{result}
{\small\sffamily\bfseries\color{deep}PROBABILITY\qquad\color{muted}60K35\quad 82B43\hfill VERSION 4\quad / \quad DECEMBER 2026}
{\color{teal}\hrule height 1.05pt}
\vspace{8pt}
{\fontsize{23.5}{27.8}\selectfont\bfseries\color{ink}
Two-sided bounds for site percolation\\on the square lattice\par}
\vspace{4pt}
{\large Su XU}\hfill
{\small\sffamily\color{muted}\href{https://orcid.org/0009-0008-9400-1624}{ORCID 0009-0008-9400-1624}}\par
\vspace{3pt}
\lead{Abstract.} We bound the critical probability of independent nearest-neighbor
site percolation on the infinite square lattice within an interval of width less
than $10^{-3}$. We vary the probabilities on the two parity classes and compare
rectangle crossings. Each adjacent pair of sites shares a 16-site region.
Two conditional inequalities on these regions and on 21-site windows give a
local redistribution of pivotal probabilities. An average over side lengths,
controlled by a fourth moment, removes the boundary error even when one
class is fully open. We prove the finite inequalities on whole parameter
segments by integer arithmetic. The Lean~4 theorem has no input hypotheses
and uses only the three standard axioms.

\boxtext{\lead{Theorem 1.} Let $\pc=\inf\{p\in[0,1]:\PP_p(0\leftrightarrow\infty)>0\}$
for sites of $\Z^2$ joined at $\ell^1$ distance one. Then
\[
  L=\frac{1764204850037}{2978896300000}
       < \pc <
  \frac{353972747}{596689980}=U .
\]
In particular, $\;\boldsymbol{0.592234395684<\pc<0.593227235021}$.
}
The exact width and its outward decimal bound are
\[
 U-L=\frac{88237482732778537}{88873878683453700000}
       <0.000992839337<0.001.
\]
We prove the strict signs by certifying two points strictly inside this interval.
The stronger closed enclosure is
\begin{equation}
 \ell=\frac{1603822590943}{2708087545455}\ \le\ \pc\ \le\
 \frac{17698637349997}{29834498999995}=u .
 \label{eq:witness}
\end{equation}

\begin{center}
\begin{picture}(422,53)
 \linethickness{.55pt}
 \put(10,15){\color{grid}\line(1,0){402}}
 \put(10,10){\color{muted}\line(0,1){10}}
 \put(412,10){\color{muted}\line(0,1){10}}
 \put(10,0){\makebox(0,0)[l]{\footnotesize\sffamily 0.59001}}
 \put(412,0){\makebox(0,0)[r]{\footnotesize\sffamily 0.59490}}
 \put(10,31){\makebox(0,0)[l]{\smallcap{v3}}}
 \put(192.86,11.9){\color{teal}\rule{81.62pt}{6.2pt}}
 \put(192.86,31){\makebox(0,0){\footnotesize\sffamily\color{deep}$L$}}
 \put(274.48,31){\makebox(0,0){\footnotesize\sffamily\color{deep}$U$}}
 \put(235,4){\color{rust}\linethickness{.9pt}\line(0,1){21}}
 \put(235,32){\makebox(0,0){\smallcap{v4}}}
\end{picture}
\end{center}
\vspace{-4pt}
\note{The interval in v3 had width $0.00489$ \cite{prev}. The central bar
is about $79.70\%$ narrower. The vertical mark shows Jacobsen's numerical
estimate $0.59274605079210(2)$ \cite{jac}, used only for orientation.}

\head{What the computation proves}
The proof works with all possible exterior configurations of a window.
It needs $96\,116\,096$ projections from the larger windows to the smaller
ones. A check of each projection links the arithmetic to an actual crossing
event. The formal result is \code{V4.interval}. The accompanying \release{}
contains the proof, finite witnesses and a second computational check.
\note{The narrow interval is a rigorous enclosure. Determining $\pc$ exactly
remains open. Section~\ref{sec:audit} gives the file names and proof map.
The last page describes the computational and AI contributions.}

\pg{The comparison}
\section{Two colors and a signed derivative}\label{sec:path}
Give each site of $\Z^2$ an independent uniform mark in $[0,1]$.
A site is open when its mark is at most its assigned probability. Write $A$ for
the sites whose coordinate sum is odd and $B$ for the even sites. We use
\[
             p_A=1-s,\qquad p_B=b(s),\qquad 0\le s\le q.
\]
To test a proposed bound $t$, set $q=1-t$ and impose $b(0)=q$,
$b(q)=t$. The final model is homogeneous. Initially, every $A$ site is
open, so the two-step graph on $B$ is a copy of the eight-neighbor matching
lattice. This makes it possible to compare two thresholds with a single
family of crossing events.

\head{The two paths}
Choose a sign $m=-1$ for $t=\ell$ and $m=1$ for $t=u$. On a segment
from $s_0$ to $s_1$ of length $d>0$, put $z=(s-s_0)/d$. Its endpoint
slopes $c_0,c_1$ specify both the slope and the probability,
\begin{equation}
 c(z)=(1-z)c_0+zc_1,\qquad
 b(s)=b(s_0)+d\left(c_0 z+\frac{c_1-c_0}{2}z^2\right).
 \label{eq:path}
\end{equation}
The data in Section~\ref{sec:knots} satisfy $0\le s\le 3/5$,
$2/5\le b\le 3/5$ and $0<c<2$. These bounds include the endpoints.
The probabilities agree at each join. Auxiliary functions used for one
segment need not agree with those for the next.

\head{Rectangle crossings}
For integers $i,j>0$, let $R_{ij}=([-i,i]\times[-j,j])\cap\Z^2$ and
let $F_{ij}$ indicate an open left-to-right path in this rectangle. For
a configuration $S$ of open sites write
\[
  I_xF(S)=F(S\cup\{x\})-F(S\setminus\{x\}),\qquad
  d_x=\begin{cases}-m&x\in A,\\m c(z)&x\in B.\end{cases}
\]
For $F=F_{ij}$, differentiating the finite product measure gives
\begin{equation}
 m\,\frac{d}{ds}\E_s F=\sum_{x\in R_{ij}}d_x\,\E_s I_x F.
 \label{eq:russo}
\end{equation}
This follows by conditioning on all sites except one and applying the
product rule. There is no division by $p_x(1-p_x)$.

\head{Plan of proof}
We redistribute the terms in \eqref{eq:russo} between neighbors. Every
interior site then has a nonnegative conditional contribution. The error
at the boundary tends to zero after averaging the rectangle sizes. If
$\mean n(s)$ denotes this average, the consequence, along $n=M^4$, is
\[
        m\bigl(\mean n(q)-\mean n(0)\bigr)\ \ge\ -Cq/M
\]
with $C$ independent of the path segment and the rectangle. A violation
of either claimed bound would make the left side tend to $-1$.
Sections~\ref{sec:local}--\ref{sec:endpoints} give this reduction.
Sections~\ref{sec:graph}--\ref{sec:kernel} supply its finite input.

\pg{The comparison}
\section{Redistribution on a common region}\label{sec:local}
For $x\in\Z^2$ let $W_x$ be the $5\times 5$ square about $x$ with its
corners removed. For neighbors $x,y$, let $H_{xy}=W_x\cap W_y$. Holding
the exterior fixed, write $\E_D$ for averaging the sites in $D$ with
their current product law. This finite sum is defined even for exteriors
of probability zero. Write $J_{xy}=\E_{H_{xy}} I_xF$.

\begin{center}\begin{picture}(416,98)
\put(20,28){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(20,28){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(20,47){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(20,47){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(20,66){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(39,9){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(39,9){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(39,28){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(39,28){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(39,47){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(39,47){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(39,66){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(39,66){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(39,85){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(58,9){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(58,9){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(58,28){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(58,28){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(58,47){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(58,47){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(58,66){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(58,66){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(58,85){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(77,9){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(77,28){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(77,28){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(77,47){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(77,47){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(77,66){\color{grid}\linethickness{.65pt}\line(1,0){19}}
\put(77,66){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(96,28){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(96,47){\color{grid}\linethickness{.65pt}\line(0,1){19}}
\put(20,28){\color{rust}\circle*{5.2}}
\put(20,47){\color{rust}\circle*{5.2}}
\put(20,66){\color{rust}\circle*{5.2}}
\put(39,9){\color{rust}\circle*{5.2}}
\put(39,28){\color{deep}\circle*{5.2}}
\put(39,47){\color{deep}\circle*{5.2}}
\put(39,66){\color{deep}\circle*{5.2}}
\put(39,85){\color{rust}\circle*{5.2}}
\put(58,9){\color{deep}\circle*{5.2}}
\put(58,28){\color{deep}\circle*{5.2}}
\put(58,47){\color{deep}\circle*{6.7}}
\put(58,66){\color{deep}\circle*{5.2}}
\put(58,85){\color{deep}\circle*{5.2}}
\put(77,9){\color{deep}\circle*{5.2}}
\put(77,28){\color{deep}\circle*{5.2}}
\put(77,47){\color{deep}\circle*{6.7}}
\put(77,66){\color{deep}\circle*{5.2}}
\put(77,85){\color{deep}\circle*{5.2}}
\put(96,28){\color{deep}\circle*{5.2}}
\put(96,47){\color{deep}\circle*{5.2}}
\put(96,66){\color{deep}\circle*{5.2}}
\put(58,47){\color{deep}\circle{11}}
\put(66,56){\makebox(0,0)[c]{\small\sffamily $x$}}
\put(77,47){\color{deep}\circle{11}}
\put(85,56){\makebox(0,0)[c]{\small\sffamily $y$}}
\put(137,82){\color{deep}\circle*{5.4}}
\put(150,82){\makebox(0,0)[l]{\small\sffamily \textbf{16 shared sites} in $H_{xy}$}}
\put(137,61){\color{rust}\circle*{5.4}}
\put(150,61){\makebox(0,0)[l]{\small\sffamily \textbf{5 remaining sites} in $W_x\setminus H_{xy}$}}
\put(131,38){\makebox(0,0)[l]{\small\sffamily For $y=x+(1,0)$ the five displacements are}}
\put(131,20){\makebox(0,0)[l]{\small\sffamily $(-2,0),\ (-2,\pm1),\ (-1,\pm2)$.}}
\end{picture}\end{center}\vspace{-4pt}

\lead{Local criterion.} For each directed edge with $H_{xy}\subseteq R_{ij}$
assign a number $h_{xy}$ determined by the configuration outside $H_{xy}$.
Assume $|h_{xy}|\le1$, and set $h_{xy}=0$ if the crossing is constant as
the sites of $H_{xy}$ vary. Call a site interior when all lattice sites
within $\ell^\infty$ distance six lie in the rectangle. On each edge with
an interior endpoint, require for $x\in A$, $y\in B$, 
\begin{equation}
       h_{xy}+h_{yx}\le -mJ_{xy}+m c(z)J_{yx}. \label{eq:pair}
\end{equation}
At every interior site $x$, require for each exterior
of $W_x$ that
\begin{equation}
            \sum_{y\sim x}\E_{W_x\setminus H_{xy}}h_{xy}\ge0 .
            \label{eq:window}
\end{equation}
Each term in \eqref{eq:window} averages just five sites. In particular,
the four terms refer to the same configuration outside $W_x$.

\head{Cancellation}
For adjacent $x\in A$, $y\in B$ with $H_{xy}\subseteq R_{ij}$ define
$f_{xy}=(h_{xy}-d_x J_{xy})/4$ and
$f_{yx}=-f_{xy}$. Put $f=0$ for other pairs, including edges whose
intersection leaves the rectangle. Write
\[
             D_x=d_x I_xF+\sum_{y\in R_{ij}} f_{xy}.
\]
The sum of $D_x$ over $R_{ij}$ equals the original sum pointwise. For
either orientation of an interior edge,
\[
 \E_{H_{xy}}\bigl[d_x I_xF+4f_{xy}\bigr]\ \ge\ h_{xy}.
\]
For an $A$ site this is equality by definition. For a $B$ site it is
\eqref{eq:pair} rearranged. Averaging over the remaining five sites and
summing over the four neighbors now gives $\E_{W_x}D_x\ge0$ by
\eqref{eq:window}. We call $h_{xy}$ a price. No independence among
the four intersecting regions is needed.
\head{Scope of the criterion}
An edge joining two noninterior sites contributes twice, with opposite
signs, before any averaging. There we only need the size and inactivity
bounds. If a window has a constant crossing response, then every smaller
intersection has constant response for each setting of the other five
sites. Both local inequalities at that window reduce to equality with zero.

\pg{The comparison}
\section{A boundary estimate uniform at full occupancy}\label{sec:boundary}
The local criterion applies away from the rectangle sides. We now bound
the remaining contribution by covariances in two thin strips. For a set $D$
write
\[
 a_D(S)=F(S\cup D)-F(S\setminus D),\qquad
 B_v=p_v(1-p_v)\E_s I_v F.
\]
All expectations may be taken in a common finite volume large enough to
contain the rectangle and its distance-three neighborhood. Sites outside
the rectangle have zero pivotal probability.

\head{Activity}
Let $D_x^r=(x+[-r,r]^2)\cap\Z^2$. A transfer at $x$ has absolute value
at most $(1+2)/4$. If $a_{D_x^2}=0$, every relevant intersection is
inactive with the exterior fixed, and both the transfer and $I_x F$ vanish.
Hence
\[
                 D_x\ \ge\ -11a_{D_x^2}.
\]
Here the bound allows two units for the derivative and one for each
position in $D_x^1$. This slack lets the proof use a square support bound.

\head{Screening by even sites}
Fix $x$. Write $D=D_x^2$, $K=B\cap D_x^3$ and $V=D\cup K$.
For any fixed exterior $S$ of $V$, monotonicity gives
\begin{equation}
 \E_V a_D \ \le\ F(S\cup V)-F\bigl(S\cup(V\setminus K)\bigr).
 \label{eq:screen}
\end{equation}
Indeed, adding $V\setminus K$ to $S$ cannot create a crossing. The added
sites lie in $A\cap D$ and all their neighbors belong to the closed set
$K$. Such isolated sites cannot participate in a crossing between distinct
sides. This proves the lower comparison for the second term in $a_D$.

When the right side of \eqref{eq:screen} equals one, open the sites of
$K$ one at a time, with $V\setminus K$ open throughout. Some site
$v\in K$ is pivotal. Specifying the other sites as at this step has
conditional probability at least $(2/5)^{49}$. Only even sites must ever
be specified closed. Each requested state has probability at least $2/5$,
and $|V|\le49$. Thus
\[
 (2/5)^{49}\E_s a_D\le \sum_{v\in K}\E_s I_v F
             \le 10\sum_{v\in K} B_v.
\]
The last inequality uses $p_v(1-p_v)\ge(2/5)^2$ on $K$. This is the
reason the estimate remains valid at $s=0$.

\head{Summation}
Every site belongs to at most 49 such screens. For each noninterior $x$
its screen lies within distance 10 of at least one line containing a side.
If $X$ and $Y$ denote these vertical and horizontal strips in the ambient
volume, the local criterion and cancellation give
\begin{equation}
 -m\,\frac{d}{ds}\E_s F
 \ \le\ C_0\left(\sum_{v\in X} B_v+\sum_{v\in Y} B_v\right),
 \qquad C_0=\frac{49\cdot110}{(2/5)^{49}}.
 \label{eq:bands}
\end{equation}
\note{The coefficient 11 and the radius-three screen are common to the
two directions. Only the prices and path data will depend on the chosen
bound. The strips in \eqref{eq:bands} may overlap at the corners because
all $B_v$ are nonnegative.}

\pg{The comparison}
\section{Averaging over both side lengths}\label{sec:avg}
For $n\ge1$ and $0\le r,k\le n$ set $i_r=20(n+r)$, $j_k=20(n+k)$ and
\[
  H_{r,k}(s)=\E_s F_{i_r j_k},\qquad
  \mean n(s)=\frac1{n^2}\sum_{r,k=1}^n H_{r,k}(s).
\]
Use the ambient square $[-40n-4,40n+4]^2\cap\Z^2$. For a rectangle
indexed by $r,k\ge1$, each strip in \eqref{eq:bands} comprises at most
$42(80n+9)\le4000n$ sites. Decreasing the corresponding index by one
moves the two sides inward by 20, past the entire strip.

\head{The fourth moment}
Let $U$ be either strip, let $F=F_{i_r j_k}$, and let $G$ be the crossing
indicator after moving the corresponding sides. Write $\eta_v$ for the
open indicator and $Z=\sum_{v\in U}(\eta_v-p_v)$. The variable $G$ is
independent of the sites in $U$. Conditioning on all sites other than $v$
gives $\E_s[F(\eta_v-p_v)]=B_v$, so
\[
       \sum_{v\in U} B_v=\E_s[(F-G)Z],\qquad
       \E_s Z^4\le |U|+6\bin{|U|}{2}\le4|U|^2 .
\]
Only fourth powers and products of pairs contribute to the moment. For
$\lambda>0$, splitting according to $|Z|\le\lambda$ or $|Z|>\lambda$
bounds $\lambda^3(F-G)Z$ by $\lambda^4|F-G|+Z^4$.

\head{Telescoping}
Shrinking the width can only help a horizontal crossing, by restricting
a path between the inner vertical sides. Shrinking the height can only
hinder it. Adding the two estimates therefore gives
\begin{align*}
 \lambda^3\Big(\sum_{v\in X}B_v+\sum_{v\in Y}B_v\Big)
 &\le\lambda^4\big(H_{r-1,k}-H_{r,k-1}\big)+8(4000n)^2 .
\end{align*}
To see the cancellation, insert and subtract $H_{r,k}$ and sum,
\begin{align*}
 \sum_{r,k=1}^n(H_{r-1,k}-H_{r,k-1})
 &=\sum_{k=1}^n(H_{0,k}-H_{n,k})\\
 &\quad+\sum_{r=1}^n(H_{r,n}-H_{r,0})\ \le\ 2n.
\end{align*}
Each probability lies in $[0,1]$. Apply \eqref{eq:bands}, average,
and take $n=M^4$, $\lambda=M^3$. Then
\[
  -m\,\mean n'(s)\le
 C_0\left(\frac{2\lambda}{n}+\frac{8(4000n)^2}{\lambda^3}\right)
      =\frac{C_0(2+8\cdot4000^2)}{M}.
\]
Integration segment by segment proves
\begin{equation}
 m\big(\mean n(q)-\mean n(0)\big)\ge -Cq/M,
 \qquad C=C_0(2+8\cdot4000^2).
 \label{eq:integral}
\end{equation}
Continuity of the finite product law suffices at the joins. In particular,
we do not differentiate any price function. The error constant need not
be small, since the certificate is independent of $M$.
\note{The choice of powers balances the terms $\lambda/n$ and
$n^2/\lambda^3$. The fourth moment is useful here because the size of
each strip grows linearly in $n$.}

\pg{The comparison}
\section{From crossings to the threshold}\label{sec:endpoints}
Write $S$ for the square lattice and $S^*$ for its matching lattice,
which also allows diagonal steps. We use three facts.
The thresholds satisfy $\pc+\ps=1$ \cite{russo}.
A rectangle without an open horizontal crossing in $S$ has a closed
vertical crossing in $S^*$. Finally, for either lattice $G$ and
$p<\pc(G)$, writing $C_0(G)$ for the open origin cluster,
\[
             n\,\PP_p\big(\card{C_0(G)}>n\big)\longrightarrow0.
\]
Indeed subcritical sharpness \cite{ab} gives finite susceptibility.
The nonincreasing sequence of tail probabilities is then summable.
The sum of the terms from $\lfloor n/2\rfloor$ through $n$ tends to zero
and bounds $n/2$ times the $n$th term from above. The formal proof derives all three facts,
including the matching-lattice version of the tail estimate.

\head{Four applications of the tail estimate}
At the right endpoint $s=q$, a crossing is an ordinary open square path
of density $t$. Failure gives a closed matching path of density $1-t$.
At $s=0$ the map $(a,b)\mapsto(a-b,a+b)$ identifies $\Z^2$ with $B$.
Between successive even sites, two nearest-neighbor steps give a matching
step in these coordinates or a repetition. A horizontal crossing therefore
projects, after dropping any odd endpoints, to an open matching path of
density $q$. If the crossing fails, all sites on the closed matching path
are even, since every odd site is open. Its steps are diagonal and project
to nearest-neighbor steps at density $1-q=t$.

There is no restriction on the projected path's shape. The map is a
bijection onto $B$, so the induced marks there are independent and
uniform. Closed sites can be handled by reflecting each mark $w$ to
$1-w$. Strict and weak inequalities at a threshold give the same
probability because uniform marks have no atoms.

Each path just described has more than $n$ distinct sites, for every
rectangle in the average. Its original displacement is at least $40n$,
at most two units are lost by dropping endpoints, and a projected step
accounts for at most two original units. The first site is on the relevant
side or one step from it. The number of possible starting sites is at most
$300n$, using three columns of height at most $80n+3$ for the projected
horizontal case. The union bound and translation invariance now give
the following limits.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Assumption & Subcritical law & $\mean n(0)$ & $\mean n(q)$\\
\midrule
$t>\pc$ & matching at $q=1-t$ & $\to0$ & $\to1$\\
$t<\pc$ & square at $t$ & $\to1$ & $\to0$\\
\bottomrule
\end{tabular}
\end{center}
\head{Proof of Theorem 1, given the local criterion}
If $\ell>\pc$, the first row for $m=-1$ contradicts \eqref{eq:integral}.
If $u<\pc$, the second row for $m=1$ gives the same contradiction.
Thus \eqref{eq:witness} holds. Direct cross multiplication gives
$L<\ell$ and $u<U$, which proves the strict inequalities. This argument
requires no assertion about crossing probabilities at criticality.

\note{The relevant Lean modules are \code{Embedding}, \code{Cross},
\code{Tails}, \code{Endpoints} and \code{Reduction}. The endpoint proof
uses the same product of uniform marks as the model definition.}

\pg{Finite geometry}
\section{A graph for the exterior of a window}\label{sec:graph}
Add two open columns just outside the vertical sides of $R_{ij}$, of the
same height as the rectangle. Treat each column as a terminal. A crossing
is equivalent to a connection between the terminals. In the reverse
direction take the path segment from the last visit to the left column
before the first visit to the right column.

\head{The state}
Fix all sites outside a region $D$, initially $W_x$ or $H_{xy}$. An
exterior link between two sites is a path with open exterior internal
vertices. Its endpoints need not be open. Record the terminal links
$\alpha_v,\beta_v$ at each site $v$ of $D$, and the pair links $E_{vw}$.
We also track whether the terminals are already connected. A crossing
after opening $T\subseteq D$ is exactly connectivity through the sites of
$T$ using these links. Splitting a path at its visits to $D$ and
concatenating the resulting pieces prove the two implications.

If the terminals are already connected or one has no link to $D$, the
crossing is constant. Conversely, for either of the two connected shapes,
when both terminals have links but are disconnected, opening all sites
connects them and closing all does not. Use the zero key, with zero price
and zero pivotal counts, for inactive states. The two possible constant
values can be identified for these purposes.

\head{Removing redundant information}
For a live state keep the two mark sets and the nontrivial pair links.
Omit loops, nearest-neighbor links and links between two sites carrying
a common terminal mark. Such connections are available without extra
data. Links incident to a site with both marks may also be omitted. If
that site opens, the crossing already occurs. If it closes, its incident
links do not contribute. The terminals may be exchanged, so store the
two mark masks in increasing numerical order.

\head{Fixing the state of one site}
Restore the implicit links that may matter, and remove a site $v$.
If $v$ closes, restrict the graph. If $v$ opens, for the remaining sites
update the Boolean entries using the old values,
\begin{align*}
 \alpha_i'&=\alpha_i\lor(\alpha_v\land E_{vi}),&
 \beta_i'&=\beta_i\lor(\beta_v\land E_{vi}),\\
 E'_{ij}&=E_{ij}\lor(E_{iv}\land E_{vj}),&
 \mathrm{done}'&=\mathrm{done}\lor(\alpha_v\land\beta_v).
\end{align*}
Here $i,j$ are local indices. A new link has a path through $v$, which
may be cut at its first and last visit to $v$. Conversely, concatenation
gives a path using the newly open site. Entries that have become irrelevant
may again be suppressed. When a mask with holes is disconnected, lack
of terminal marks is still sufficient to declare inactivity. We do not
need the converse for such masks.

\note{The invariant on retained links is \code{V4.Net.Rep}. In particular
\code{Rep.grow} justifies the open update when edges incident to doubly
marked vertices were omitted.}
\head{A size check}
Index the $5\times5$ square by 25 positions and pad unavailable sites
by zeros. Two mark masks and a pair matrix use $25+25+25^2=675$ bits.
The inactive key has no marks. A live key always has both mark masks
nonempty, so it cannot be confused with this key.

\pg{Finite geometry}
\section{Why the exterior list covers every case}\label{sec:coverage}
For an interior $W_x$ only the occupied exterior neighbors can transmit
links. Number them in cyclic order as in the diagram, starting at $(3,-1)$
relative to $x$.
\begin{center}\begin{picture}(416,125)
\put(38,46){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(38,46){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(38,62){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(38,62){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(38,78){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(54,30){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(54,30){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(54,46){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(54,46){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(54,62){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(54,62){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(54,78){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(54,78){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(54,94){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(70,30){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(70,30){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(70,46){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(70,46){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(70,62){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(70,62){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(70,78){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(70,78){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(70,94){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(86,30){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(86,46){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(86,46){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(86,62){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(86,62){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(86,78){\color{grid}\linethickness{.65pt}\line(1,0){16}}
\put(86,78){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(102,46){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(102,62){\color{grid}\linethickness{.65pt}\line(0,1){16}}
\put(38,46){\color{deep}\circle*{4.2}}
\put(38,46){\color{rust}\linethickness{.4pt}\line(-1,0){16}}
\put(38,46){\color{rust}\linethickness{.4pt}\line(0,-1){16}}
\put(38,62){\color{deep}\circle*{4.2}}
\put(38,62){\color{rust}\linethickness{.4pt}\line(-1,0){16}}
\put(38,78){\color{deep}\circle*{4.2}}
\put(38,78){\color{rust}\linethickness{.4pt}\line(-1,0){16}}
\put(38,78){\color{rust}\linethickness{.4pt}\line(0,1){16}}
\put(54,30){\color{deep}\circle*{4.2}}
\put(54,30){\color{rust}\linethickness{.4pt}\line(-1,0){16}}
\put(54,30){\color{rust}\linethickness{.4pt}\line(0,-1){16}}
\put(54,46){\color{deep}\circle*{4.2}}
\put(54,62){\color{deep}\circle*{4.2}}
\put(54,78){\color{deep}\circle*{4.2}}
\put(54,94){\color{deep}\circle*{4.2}}
\put(54,94){\color{rust}\linethickness{.4pt}\line(-1,0){16}}
\put(54,94){\color{rust}\linethickness{.4pt}\line(0,1){16}}
\put(70,30){\color{deep}\circle*{4.2}}
\put(70,30){\color{rust}\linethickness{.4pt}\line(0,-1){16}}
\put(70,46){\color{deep}\circle*{4.2}}
\put(70,62){\color{deep}\circle*{4.2}}
\put(70,78){\color{deep}\circle*{4.2}}
\put(70,94){\color{deep}\circle*{4.2}}
\put(70,94){\color{rust}\linethickness{.4pt}\line(0,1){16}}
\put(86,30){\color{deep}\circle*{4.2}}
\put(86,30){\color{rust}\linethickness{.4pt}\line(1,0){16}}
\put(86,30){\color{rust}\linethickness{.4pt}\line(0,-1){16}}
\put(86,46){\color{deep}\circle*{4.2}}
\put(86,62){\color{deep}\circle*{4.2}}
\put(86,78){\color{deep}\circle*{4.2}}
\put(86,94){\color{deep}\circle*{4.2}}
\put(86,94){\color{rust}\linethickness{.4pt}\line(1,0){16}}
\put(86,94){\color{rust}\linethickness{.4pt}\line(0,1){16}}
\put(102,46){\color{deep}\circle*{4.2}}
\put(102,46){\color{rust}\linethickness{.4pt}\line(1,0){16}}
\put(102,46){\color{rust}\linethickness{.4pt}\line(0,-1){16}}
\put(102,62){\color{deep}\circle*{4.2}}
\put(102,62){\color{rust}\linethickness{.4pt}\line(1,0){16}}
\put(102,78){\color{deep}\circle*{4.2}}
\put(102,78){\color{rust}\linethickness{.4pt}\line(1,0){16}}
\put(102,78){\color{rust}\linethickness{.4pt}\line(0,1){16}}
\put(118,46){\color{rust}\circle*{5.4}}
\put(128,46){\makebox(0,0){\scriptsize\sffamily\color{rust}0}}
\put(118,62){\color{rust}\circle*{5.4}}
\put(128,62){\makebox(0,0){\scriptsize\sffamily\color{rust}1}}
\put(118,78){\color{rust}\circle*{5.4}}
\put(128,78){\makebox(0,0){\scriptsize\sffamily\color{rust}2}}
\put(102,94){\color{rust}\circle*{5.4}}
\put(112,103){\makebox(0,0){\scriptsize\sffamily\color{rust}3}}
\put(86,110){\color{rust}\circle*{5.4}}
\put(86,119){\makebox(0,0){\scriptsize\sffamily\color{rust}4}}
\put(70,110){\color{rust}\circle*{5.4}}
\put(70,119){\makebox(0,0){\scriptsize\sffamily\color{rust}5}}
\put(54,110){\color{rust}\circle*{5.4}}
\put(54,119){\makebox(0,0){\scriptsize\sffamily\color{rust}6}}
\put(38,94){\color{rust}\circle*{5.4}}
\put(28,103){\makebox(0,0){\scriptsize\sffamily\color{rust}7}}
\put(22,78){\color{rust}\circle*{5.4}}
\put(12,78){\makebox(0,0){\scriptsize\sffamily\color{rust}8}}
\put(22,62){\color{rust}\circle*{5.4}}
\put(12,62){\makebox(0,0){\scriptsize\sffamily\color{rust}9}}
\put(22,46){\color{rust}\circle*{5.4}}
\put(12,46){\makebox(0,0){\scriptsize\sffamily\color{rust}10}}
\put(38,30){\color{rust}\circle*{5.4}}
\put(28,21){\makebox(0,0){\scriptsize\sffamily\color{rust}11}}
\put(54,14){\color{rust}\circle*{5.4}}
\put(54,5){\makebox(0,0){\scriptsize\sffamily\color{rust}12}}
\put(70,14){\color{rust}\circle*{5.4}}
\put(70,5){\makebox(0,0){\scriptsize\sffamily\color{rust}13}}
\put(86,14){\color{rust}\circle*{5.4}}
\put(86,5){\makebox(0,0){\scriptsize\sffamily\color{rust}14}}
\put(102,30){\color{rust}\circle*{5.4}}
\put(112,21){\makebox(0,0){\scriptsize\sffamily\color{rust}15}}
\put(157,107){\makebox(0,0)[l]{\small\sffamily \smallcap{EXTERIOR CONTACTS}}}
\put(157,85){\makebox(0,0)[l]{\small\sffamily Twenty edges leave $W_x$. The four corner}}
\put(157,70){\makebox(0,0)[l]{\small\sffamily contacts each receive two edges.}}
\put(157,47){\makebox(0,0)[l]{\small\sffamily The 16 contacts split into four triples}}
\put(157,32){\makebox(0,0)[l]{\small\sffamily and four singletons. A triple has at most}}
\put(157,17){\makebox(0,0)[l]{\small\sffamily two occupied runs, so there are at most 12.}}
\end{picture}\end{center}\vspace{-6pt}

\head{Two noncrossing tests}
Restrict exterior connectivity to occupied runs of these contacts. If
$a,b,c,d$ occur in cyclic order and $a\sim c$, $b\sim d$ in this
partition, then $a\sim b$. Indeed two disjoint paths in the exterior
cannot connect alternating boundary points. One can draw the edges to
the contacts from the boundary of the union of the window's unit cells
and apply separation in the exterior disk on the sphere. For a corner
contact with two such edges, take one of the two consecutive occurrences.
The formal proof establishes this separation by parity on lattice faces.

In a live state two distinct classes meet the terminals. Mark them in
order of first occurrence. The partition must remain noncrossing after
these two classes are joined. To see this, extend the two terminal columns
above the rectangle and connect them along the row two units above its
top. The added path only joins the two terminal components. Both tests
are necessary. Enforcing necessity suffices for coverage.

\head{Exhaustion by prefixes}
The $2^{16}$ occupation words reduce to $8\,484$ layouts under rotations
and reflections. For a layout with $k$ runs we build the relation in run
order. A new run can start a new ordinary class, join any earlier ordinary
class, or receive either terminal mark. The second mark can first appear
only after the first. Keep ordinary and merged noncrossing at each step.
All rules are inherited by prefixes, including the use of a mark on
the first occurrence of a terminal class. A live record must have both
marks by the end.

The checker verifies a list by testing every allowed extension of every
represented prefix. A witness to the extension must agree on the old
prefix. Consecutive rows sharing that prefix allow an extension to be
witnessed elsewhere in the same block. Induction starts with the empty
prefix. A further inclusion check retains every completed live record.
Taking products with layouts gives $31\,267\,515$ cases before graph
reduction. For each case, two window sites are linked via the exterior
if they touch the same exterior class. The terminal marks are read in the
same way. Adding the direct links gives the graph of Section~\ref{sec:graph}.

The verified inclusion covers these cases by $750\,907$ window rows up
to symmetry. We use only coverage, with no minimality requirement.
The formal result \code{V4.Front.admit\_window} also supplies the actual
placement of each window in the grid.

\pg{Finite geometry}
\section{Projection and pivotal counts}\label{sec:projection}
Orient a window so that $x=(0,0)$ and $y=(1,0)$ in local coordinates.
Fix the five sites in $W_x\setminus H_{xy}$, using the updates of
Section~\ref{sec:graph}. There are four orientations and 32 assignments
per window. The resulting $96\,116\,096$ requests are matched to a table
of $761\,287$ intersection graph rows, including an inactive row.

\head{Orientation and identification}
Use column-major indices $5(a+2)+(b+2)$ for $(a,b)$, so $x$ and $y$
have indices 12 and 17. Each intersection row carries a label $r$ and
the label $\bar r$ for the view from the other end under $(a,b)\mapsto
(1-a,b)$. Reflection $(a,b)\mapsto(a,-b)$ preserves the first label.
Both reflection lookups are checked against the graph table. Ordering
of the graph keys is strict, making the label of a given key unambiguous.
These facts ensure that the view obtained from a rotated or reflected
window agrees with the one used to define the physical price. They also
justify the use of a single price on each directed edge. Different keys
may use the same label.

\head{Pivotal profiles}
For $v=x,y$, let $N_v(a,b)$ count the settings of $H_{xy}\setminus\{v\}$
in which $v$ is pivotal and exactly $a$ sites of its own color and $b$ of
the other color are open. There are seven and eight possible sites in
the two groups. With $P=p_v$ and $Q$ the other probability,
\begin{equation}
 J_v=\sum_{a=0}^7\sum_{b=0}^8
       N_v(a,b) P^a(1-P)^{7-a} Q^b(1-Q)^{8-b}.
 \label{eq:pivot}
\end{equation}
Here $J_x=J_{xy}$ and $J_y=J_{yx}$. No binomial multiplier is missing,
since the entries count assignments.

We compute both profiles by deleting the indices
\[
        10,\ 6,\ 15,\ 21,\ 14,\ 19,\ 8,\ 7,\ 23,\ 22,\ 18,\ 13,\ 11,\ 16
\]
in that order. At a deletion the count polynomial is the closed child's
polynomial plus the open child's polynomial times a variable marking the
deleted site's color. Equality of the child graphs permits sharing.
At the two-site leaf, fix the other site closed and then open. In each
case the test is whether the terminals are disconnected and $v$ touches
both. This accounts for all 15 sites other than the pivot.

\head{Connecting the tables}
The initial profiles are matched to $200\,102$ labels, including zero.
For every graph the check compares the pair of labels and both complete
profiles to one record. This allows sharing prices without assuming
a hash is injective or that equal pivotal profiles determine every
feature of a graph. The $128$ projections of each window are checked
with their labels as well as their keys.
\note{Formally the price lookup returns label zero for a missing key.
Every projection needed at an interior site is present when its window
is live. An inactive intersection is assigned label zero even without a
live-window witness. This also gives the required inactivity condition
near the boundary.}

\pg{Integer certificates}
\section{Signing the polynomials on a segment}\label{sec:sign}
Put $B_{n,j}(z)=\bin nj z^j(1-z)^{n-j}$. For each segment, label $r$
and center color $a$, the price used in the proof is
\[
 h_a(r,z)=2^{-38}\left(\sum_{j=0}^4 C_{a,r,j} B_{4,j}(z)-e_r\right).
\]
Integer controls $C$ and biases $e$ are nonnegative and at most $2^{37}$.
The bias is constant in $z$. Thus $|h_a|\le1$, and the entire word for
label zero is checked to vanish. For $x$ of color $a$, set $h_{xy}$ to
this price for the oriented graph on $H_{xy}$.

\head{Pair test}
Use the labels $r,\bar r$ of Section~\ref{sec:projection} viewed first
from $A$. The polynomial to be proved nonnegative is
\begin{equation}
      -m J_x+m c J_y-h_A(r,z)-h_B(\bar r,z).
      \label{eq:pairtest}
\end{equation}
The $A$ pivot in \eqref{eq:pivot} leaves seven linear and eight quadratic
site probabilities. The $B$ pivot leaves eight linear and seven quadratic
ones, multiplied here by the linear slope. Both terms thus have degree
at most 23. Elevate the price terms to that degree as well.

\head{Window test}
In each direction the five sites have one site of the center color and
four of the opposite color. A particular assignment with $a'$ and $b'$
open sites in these two groups has weight
\[
  w_{a'b'}=P^{a'}(1-P)^{1-a'}Q^{b'}(1-Q)^{4-b'}.
\]
Over all four directions, group the labels by $g=5a'+b'$. The ten
group sizes are $4,16,24,16,4$ twice, counting repetitions. Write $T_g$
for the resulting multiset. For each window row and center color verify
\begin{equation}
        \sum_{g=0}^9 w_{\lfloor g/5\rfloor,\,g\bmod 5}
                       \sum_{r\in T_g} h_a(r,z)\ \ge\ 0 .
        \label{eq:wintest}
\end{equation}
The assignment degrees are at most 9 and 6 for $A$ and $B$ centers.
We elevate the products to degrees 38 and 30, respectively.

\head{One-sided integer bounds}
In the basis $z^j(1-z)^{n-j}$ products are ordinary convolutions.
Elevation by $k$ multiplies the coefficient array by that of $(1+X)^k$.
For \eqref{eq:pairtest} use these unnormalized coefficients. For
\eqref{eq:wintest} divide the coefficient at $j$ by $\bin nj$. Bound the
positive weights from below and the subtracted weights from above on a
grid of mesh $2^{-56}$, with the price denominator accounted for exactly.
Integer cross products verify the direction of each rounding. All control
and count factors are nonnegative. A nonnegative lower bound on every
coefficient therefore proves both tests for $0\le z\le1$, including any
zero coefficients at the initial point.
\note{For example, a control at index $k$ in the price part of
\eqref{eq:pairtest} receives the factor
$\bin4k\bin{19}{j-k}2^{18}$ at coefficient $j$ after multiplication
by $2^{56}$. Here $\bin{19}{j-k}=0$ outside the range $0\le j-k\le19$.
The factor is integral because the price denominator is $2^{38}$.}

\pg{Integer certificates}
\section{Exact path data}\label{sec:knots}
One slope table suffices to reconstruct both paths for \eqref{eq:witness}.
Read the two lower columns consecutively. The lower path has
$s_j=j/100$ for $0\le j\le40$ and $s_{41}=1-\ell$. The upper path has
$s_j=j/40$ for $0\le j\le16$ and $s_{17}=1-u$. Set $b_0=s_{\rm last}$
on each path. Compute successive probabilities by
\[
     b_{j+1}=b_j+(s_{j+1}-s_j)(c_j+c_{j+1})/2 .
\]
The integer entries below already incorporate the final slope changes.
\begin{center}\small\renewcommand{\arraystretch}{1.07}
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
\multicolumn{4}{c}{\smallcap{LOWER PATH}} & \multicolumn{2}{c}{\smallcap{UPPER PATH}}\\
\cmidrule(lr){1-4}\cmidrule(l){5-6}
$j$ & $10^{12}c_j$ & $j$ & $10^{12}c_j$ & $j$ & $10^{12}c_j$\\\midrule
0 & 156202400000 & 21 & 406981500000 & 0 & 172660300000\\
1 & 167634100000 & 22 & 424066700000 & 1 & 193287100000\\
2 & 177463200000 & 23 & 441946600000 & 2 & 214040700000\\
3 & 187759600000 & 24 & 460678900000 & 3 & 238016900000\\
4 & 197410500000 & 25 & 480298600000 & 4 & 264200400000\\
\addlinespace[2pt]
5 & 206671700000 & 26 & 500895900000 & 5 & 292615400000\\
6 & 216229300000 & 27 & 522568400000 & 6 & 323844400000\\
7 & 226162800000 & 28 & 545382300000 & 7 & 358229700000\\
8 & 236443900000 & 29 & 569426900000 & 8 & 396310900000\\
9 & 247016300000 & 30 & 594833900000 & 9 & 438732900000\\
\addlinespace[2pt]
10 & 257943100000 & 31 & 621762800000 & 10 & 486385700000\\
11 & 269151300000 & 32 & 650294800000 & 11 & 540170700000\\
12 & 280745100000 & 33 & 680589800000 & 12 & 601446200000\\
13 & 292761600000 & 34 & 712829500000 & 13 & 671860800000\\
14 & 305185700000 & 35 & 747184100000 & 14 & 753580300000\\
\addlinespace[2pt]
15 & 318075900000 & 36 & 783375575925 & 15 & 849903900000\\
16 & 331470000000 & 37 & 822632275925 & 16 & 965591300000\\
17 & 345378000000 & 38 & 864696875925 & 17 & 1001308499999\\
18 & 359843800000 & 39 & 909823775925 &  & \\
19 & 374915900000 & 40 & 958868000000 &  & \\
20 & 390640800000 & 41 & 998924600001 &  & \\
\bottomrule\end{tabular}\end{center}

\head{Why the inner endpoints are convenient}
The original candidates have terminal probabilities $L,U$. Their last
slope integers are $998924600000$ and $1001308500000$, respectively.
Use $m=-1$ for the lower path and $m=1$ for the upper path. Put
$S=10^{12}$ and $d=q-2/5$ for the original final abscissa $q$. Denote
the last two original slope integers by $a,b$. Change $b$ to $b-m$ and $q$ to
$q+\delta$, where
\[
                \delta=\frac{m d}{4S+a+b-m}.
\]
The initial probability changes by $\delta$, as do the intermediate
probabilities before the last segment. The final probability changes
by $\delta+[\delta(a+b-m)-md]/(2S)=-\delta$. It remains complementary
to the last abscissa. Its value is $\ell$ or $u$, as appropriate.

The Lean proof uses the shifted paths throughout. The small perturbation
is a way to choose the new data. It requires a sign check on the new paths,
which the certificate supplies. No quantitative continuity estimate for
the slack in a rounded inequality is used.

\pg{Integer certificates}
\section{From binary data to Lean theorems}\label{sec:kernel}
The companion archive supplies candidate integers. Every use of these
integers in the proof is constrained by a theorem. In particular, the
reader that assembles declarations from bytes is outside the mathematical
argument. An arbitrary choice of values would have to satisfy the same
checks.

\head{Row inclusion}
Suppose a table of requested rows must be covered by a table of supplied
rows. Concatenate their bit columns, add flags for valid and requested
rows, and permute all the columns by the same network of swaps. Each
stage exchanges disjoint pairs at a fixed displacement. Disjointness is
verified, so each stage is an involution. No requested row may be first,
and each requested row must have a valid, identical predecessor. Following
predecessors strictly decreases the index and ends at a supplied row.
This verifies inclusion even with repeated requests, and does not require
checking a sorting algorithm. The implementation checks whole columns
at once using bitwise operations.

\head{Coefficient arithmetic}
To certify the small probability polynomials we evaluate nonnegative
integer polynomials at $2^{2688}$. The proof checks that their sum of
coefficients is smaller than the radix before using digit extraction.
For example, the linear factors for the odd color have coefficients
$1-s_0,1-s_1$ after dividing out their common denominator. For the even
color the corresponding unnormalized quadratic coefficients are
$b_0,\,2b_0+dc_0,\,b_1$ by \eqref{eq:path}. The complementary factors
are obtained by subtracting from the coefficients of $1$ in the same
degree. Comparisons to rounded weights are verified by multiplication.

For the large tables, 256 rows are operated on together. A lookup proof
binds each price word to its label. A bit transpose regroups the entries
for each segment and each color. The proof bounds both sides of the packed
comparisons below $2^{111}$ in each 112-bit field. Inserting a high bit
on the right before subtracting the left prevents borrowing between fields.
Every high bit survives exactly when all the comparisons hold. The
implementation proves the extraction, alignment and size bounds, including
the links between the lookup indices and the geometric rows.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Check & Rows before padding & Entries per row & Coefficients\\
\midrule
Intersection & $200\,102$ & $58\cdot24$ & $278\,541\,984$\\
Window & $750\,907$ & $58\cdot(39+31)$ & $3\,048\,682\,420$\\
\bottomrule
\end{tabular}
\end{center}
Padding the last blocks brings the row counts to $200\,192$ and
$751\,104$. Only the original rows are needed to cover the geometric
requests. The table counts omit padding.

The tables cover both paths. The local construction of Section~\ref{sec:local}
uses \eqref{eq:pairtest} and \eqref{eq:wintest} through
\code{V4.Net.exact\_prices} and \code{V4.Net.bill\_windows}. The theorem
\code{V4.verified} supplies all three inputs for the path argument,
including exterior coverage. This completes the proof of Theorem~1.

\pg{Discovery and cross-checks}
\section{Finding and testing the certificate}\label{sec:search}
The point of the larger intersection is to retain information that is lost
when only a small neighborhood of the pivot is visible. The search for
prices used a richer family of corrections than the final proof requires.
We describe the distinction here because both sets of files accompany
the paper.

\head{Discovery}
Start with the 13-site $\ell^1$ ball of radius two. Its intersections with
the corresponding balls at an axial neighbor and at a diagonal neighbor
each have eight sites. An axial correction enters with opposite signs at
the ends of an edge. A diagonal correction is antisymmetric under exchange
of its same-color centers. Conditioning on the larger 21-site window
allows these short corrections to be combined with a new axial correction
on 16 sites. Two
different exterior states that agree on a short response can be priced
separately whenever the larger response distinguishes them. In the
numerical search the short table has $2\,525$ axial entries and
$1\,910$ diagonal pairs per color, or $6\,345$ entries altogether.

On a fixed path, sign conditions on coefficients become linear inequalities
in the auxiliary weights. We used violated inequalities to refine trial
weights. For the proof, we formed candidate edge prices from conditional
pivotal terms and corrections, approximated their profiles with quartics
and adjusted interior controls for the pair constraints. Rounding and
testing the two sets of inequalities produced the final data. The proof
needs a feasible point. It makes no assertion of optimality for the path,
the prices or the window size.

\head{A separate computational check}
The Python and Rust supplement retains the short corrections and projects
the 21-site window onto the smaller shapes. Its first exterior enumeration
starts with occupied runs. A second starts with individual contacts and
contracts components. Their graph-to-row lists agree. The program also
builds the Boolean responses on the 16-site intersections and checks the
assigned labels under reflection and exchange. Two implementations check
the resulting coefficient inequalities, one using direct convolution and
the other using packed integer products. The implementations share input
data and some geometric tables.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Path & Segments & Positions per pass & Least positive bound\\
\midrule
Lower, original or shifted & 41 & $1\,811\,420\,590$ & $84\,845$\\
Upper, original or shifted & 17 & $751\,076\,830$ & $1\,500$\\
\bottomrule
\end{tabular}
\end{center}
These bounds are in units of $10^{-14}$ for four times the conditional
score in that calculation. Each path has $374\,499$ structural zeros, all
in the initial segment at even centers. The table counts $631\,157$
nonempty rows with $39+31$ coefficients per segment. The other $119\,750$
rows have zero contribution, checked separately. Both original and
shifted paths were checked. In particular these counts describe a
different computation from the all-row check in Section~\ref{sec:kernel}.
No output of the Python or Rust verifier is a premise of the Lean theorem.

\pg{Reproducibility}
\section{Reproducing the formal result}\label{sec:audit}
The \release{} supplies the source archive \code{square-site-v4-lean.zip}
and the data archive \code{square-site-v4-witness.zip}. The companion
\code{square-site-v4-verification.zip} runs the checks of
Section~\ref{sec:search} separately. The SHA-256 list covers these downloads,
this article and its source archive \code{square-site-v4-tex.zip}.

\head{Model and dependencies}
The proof uses Lean 4.36.0 and the corresponding Mathlib release. It fixes
the model of D.~Seung's \pin{} \cite{seung}. The file
\code{Statements.lean} is unchanged. It defines independent uniform marks
by the infinite product measure and $\pc$ as the infimum in $[0,1]$ of
levels with positive probability of an infinite open origin cluster.
The full upstream revision is

\centerline{\sha{1900c37f3b6624e97d83e071880b4c7b7b9f3800}}

The source archive identifies the exact upstream files. The build program
reconstructs the required sources, including the matching-lattice
adaptation, and checks every source hash before compilation.

\head{Proof map}
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Lean declaration & Role\\
\midrule
\code{V4.Front.admit\_window} & Coverage in actual window coordinates\\
\code{V4.Data.tiled} & Exhaustion of planar exterior cases\\
\code{V4.Data.history} & Pivotal count recurrence\\
\code{V4.Data.allMaps} & Projections to the intersection graph table\\
\code{V4.Data.allClaims} & Pair inequalities and profile readback\\
\code{V4.Data.payments} & Window inequalities and label readback\\
\code{V4.Front.Rules.local\_test} & Conditional redistribution and support\\
\code{V4.enclosure} & The two closed witness bounds\\
\code{V4.interval} & The strict rational interval\\
\code{V4.under\_one\_thousandth} & Strict interval with the width bound\\
\bottomrule
\end{tabular}
\end{center}

\head{Trust and replay}
Follow the source archive's README to obtain the pinned upstream project
and run the build in an empty object directory. The driver uses ordinary
Lean declarations. For instance, an equality of a closed Boolean test
with \code{true} can be certified by reflexivity because the kernel checks
definitional equality. The data files contain no executable proof objects.
A second Lean file imports the result and checks the displayed statements.

\boxtext{The theorem \code{V4.interval} has no input hypotheses.
Its \code{\#print axioms} report consists of \code{propext},
\code{Classical.choice} and \code{Quot.sound}. There is no
\code{native\_decide} dependency.}

Proof checking relies on the Lean kernel and the specified model. The
finite checks introduce no axiom asserting a compiler result. We also used
\code{leanchecker} to replay 18 selected modules from their imports with
the same kernel. The source build covers all 1,692 project modules.

\pg{Context and sources}
\section{Context and contributions}
The work builds on the use of parity interpolation and finite pivotal
comparisons for site percolation. Earlier computer-assisted bounds include
the work of Niedbala Giraudin \cite{ng}. Seung's formalization \cite{seung}
supplies the starting model and substantial geometric and probabilistic
infrastructure. His research note \cite{note} also studies overlapping
regions, interpolation and Bernstein coefficient inequalities.

In the preceding version \cite{prev} the interval was
$[0.59001,0.5949]$. Its Lean proof used two native decisions. The main
changes here are the 21-site conditional comparison, the reduction to
prices on a shared 16-site region, the boundary argument that averages
over both side lengths, and the kernel proofs of coverage and arithmetic.
The lower and upper bounds both change.

\head{Contributions and computational assistance}
Su XU selected the problem, set the targets, directed the project and
provided the computing environment. OpenAI ChatGPT in Codex developed
the mathematical arguments, wrote and ran the search and verification
programs, produced the Lean formalization and drafted the manuscript.
Numerical optimization guided the search. The proof relies on explicit
integer certificates. The source supplement credits the upstream proofs
and identifies local adaptations, including the work on the matching
lattice.

\head{Data availability}
The source and data archives are linked from the \release{}. The
preprint record is \href{https://hexagonmath.org/abs/2611.01212}{Hexagon
2611.01212}. The versioned references below identify earlier statements
even if a later revision changes a bound.

\end{document}